\documentclass[11pt]{article}
\usepackage{amsmath,amssymb,hyperref}
\newcommand{\R}{\mathbb R}
\newcommand{\Sp}{\operatorname{Sp}}
\newcommand{\Sym}{\operatorname{Sym}}
\title{Prescribing the return jet of a fixed billiard orbit}
\author{requirebuzz}\date{}
\begin{document}\maketitle
\begin{abstract}
We prescribe the complete finite symplectic return jet of a fixed polygonal orbit in an analytic strictly convex Euclidean billiard. The prescribed normals must strictly support all the vertices. In dimension \(m+1\), the number of reflections sufficient in the worst case is of order \(k^m\) for \(k\)-jets, matching a dimension lower bound. The Hessians of the walls can be chosen using only the target linear part. A constructive factorization into 17 negative lenses provides the linear correction. In the plane, we give smaller bounds and attain the top-order dimension lower bound with identity linear return, for periods at least five.
\end{abstract}

\section{Setup and statements}
Let \(m\ge1\), \(k\ge2\), and let \(P_1,\dots,P_q\) be distinct points of \(\R^{m+1}\), read cyclically. Write \(l_i=|P_{i+1}-P_i|\), \(u_i=(P_{i+1}-P_i)/l_i\), \(u_0=u_q\), and assume \(u_{i-1}\ne u_i\). Prescribe the exterior normals \(n_i=(u_{i-1}-u_i)/|u_{i-1}-u_i|\) and suppose that
\[
                 n_i\cdot(P_j-P_i)<0\quad(j\ne i). \tag{1}
\]
Return coordinates are the displacement \(x\) of the incoming oriented line's crossing of \(P_1+u_0^\perp\) and the transverse component \(y\) of its unit direction, in the same orthonormal frame. Their symplectic form is \(\sum dx_a\wedge dy_a\); the usual collision-section return is locally conjugate to this return, denoted \(F\).

Write \(k+1=am+b\), \(0\le b<m\), and \(D_m(k+1)=(a+1)^{m-b}(a+2)^b\).
\paragraph{Theorem 1.}
If \(q\ge D_m(k+1)+16\), every symplectic \(k\)-jet fixing zero occurs as the jet of \(F\) in a bounded real-analytic billiard with all principal curvatures positive. The prescribed orbit has minimal period \(q\). The second fundamental forms can be chosen using only the target's linear part and then kept fixed.
\paragraph{Theorem 2.}
Surjectivity for a fixed admissible polygon requires
\[
 q\ge\left\lceil
 \frac{\binom{2m+k+1}{2m}-1-2m}{\binom{m+k+1}{m}-1-m}
 \right\rceil .
\]
Thus the order of the worst-case threshold is \(k^m\) at fixed \(m\). Prescribing the top order with the walls already fixed through degree \(k\) requires
\[
       q\ge \left\lceil\frac{\binom{2m+k}{k+1}}
                                     {\binom{m+k}{k+1}}\right\rceil .
\]
\paragraph{Theorem 3.}
In the plane \(q\ge\max(7,k+3)\) suffices for arbitrary jets; for identity linear part \(q\ge\max(5,k+2)\) suffices. In particular the first nonzero return displacement can be exactly of order \(q-1\) on every admissible planar polygon of period \(q\ge5\).

\section{The linear recurrence}
Transport the transverse orthonormal frame \(U_{i-1}\) by the reflection in \(n_i^\perp\) to \(U_i\), and use an orthonormal tangent frame \(E_i\) for the wall
\[
 P_i+E_i t+n_i h_i(t),\quad h_i(0)=0,\quad Dh_i(0)=0,\quad -D^2h_i(0)>0.
\]
Put \(s_i=u_{i-1}\cdot n_i>0\), \(C_i=U_{i-1}^{t}E_i\), which is invertible by transversality. At an arbitrary section the form \(v\cdot dP\) changes by an exact differential on moving the crossing along its unit line. At the wall it is invariant under reflection because the velocity difference is normal. This verifies preservation of the section symplectic form. The first-order contact coordinate is \(t=C_i^{-1}x_i\), and \(U_i^tE_i=C_i\). Differentiating \(v-2(v\cdot n)n\), with normal variation \(-E_i D^2h_i(0)t\), gives the linear kick and flight
\[
 y_i^+=y_i^- -S_i x_i,\quad x_{i+1}=x_i+l_i y_i^+,\quad
 y_{i+1}^-=y_i^+,\qquad
 S_i=2s_i C_i^{-t}(-D^2h_i(0))C_i^{-1}.
\]
Here \(x_i^+=x_i^-=x_i\); the positive definite symmetric \(S_i\) are arbitrary. With \(l_0=l_q\), choose positive \(d_i\) satisfying \(d_i d_{i+1}=l_i\) for \(0\le i\le q\), with no periodicity requirement. Set \(x_i=d_i X_i\), including \(x_0=x_1-l_0y_1^-\). Then
\[
 \begin{aligned}\binom{X_{i+1}}{X_i}&=J(T_i)\binom{X_i}{X_{i-1}},&
 J(T)&=\begin{pmatrix}T&-I\\I&0\end{pmatrix},\\
 T_i&=d_i^2((l_i^{-1}+l_{i-1}^{-1})I-S_i)<c_i I,&
 c_i&=d_i^2(l_i^{-1}+l_{i-1}^{-1})>0.\end{aligned}\tag{2}
\]
The two endpoint coordinate changes to these pairs are anti-symplectic, by \(d_i d_{i-1}=l_{i-1}\). The frame mismatch at the end acts on both components by the same orthogonal matrix. Thus any prescribed linear return corresponds to prescribing a particular symplectic product in (2).

\paragraph{Seventeen factors.}
Every \(M\in\Sp(2m,\R)\) is a product of exactly 17 matrices \(J(T)\) with \(T\) symmetric negative definite. Put \(R=J(0)\), \(U(P)=\left(\begin{smallmatrix}I&P\\0&I\end{smallmatrix}\right)\), \(L(Q)=U(Q)^t\). If the left column blocks of \(M\) are \(A_0,C_0\), then \(A_0+iC_0\) is invertible, since its Hermitian Gram matrix is \(A_0^tA_0+C_0^tC_0>0\). For some \(t>0\) the top left block \(A\) of \(U(tI)M=\left(\begin{smallmatrix}A&B\\ C&D\end{smallmatrix}\right)\) is therefore invertible. Write \(A-I=PQ\) for symmetric \(P,Q\). Indeed, on each real rational canonical summand of \(Z=A-I\), the coefficient of \(X^{\deg f-1}\) in the product modulo \(f\) defines a nondegenerate symmetric form \(\R[X]/(f)\) for which multiplication by \(X\) is self-adjoint. Nondegeneracy follows by multiplying a nonzero degree-\(j\) class by \(X^{\deg f-1-j}\). Its direct sum matrix \(H\) gives \(P=H^{-1},Q=HZ\). Scale one factor down and the other up so \(P<I\).
Matrix multiplication gives
\[
 M=U(-tI)L((C-Q)A^{-1})U(P)L(Q)U(A^{-1}(B-P)).
\]
The displayed inputs are symmetric by the symplectic block identities and \(A=I+PQ\). Replacing both lower shears by \(L(V)=-RU(-V)R\) leaves five upper shears separated by four \(R\)'s. For \(T<I\) use \(U(T)=J(T-I)J(-I)^2\); for any symmetric \(T\) use, with \(E=-\delta I\),
\[
 U(T)=J(T-I+2E^{-1})J(-I)J(E-I)J(2E^{-1})J(E).
\]
Both follow by block multiplication. Taking \(\delta>0\) small makes every input negative definite. The first and third upper shears admit the short formula. Replace each adjacent triple \(J(A')R J(B')\) by \(-J(A'+B')\); all four signs cancel. The count is \(2\cdot3+3\cdot5+4-2\cdot4=17\).

\section{Interpolation and prescriptions at higher order}
Let \(V\) be the initial linear variation space and \(W_i\subset V^*\) the span of the components of \(X_i\). Adjacent \(W_i\)'s are complementary Lagrangians. In (2), disregarding the upper bounds, choosing the symmetric \(T_i\) allows the next \(W_{i+1}\) to be any Lagrangian transverse to \(W_i\).
For \(r=k+1\) the condition used is
\[
         \sum_{i=1}^{N}\Sym^r W_i=\Sym^r V^*. \tag{3}
\]
It implies the same condition in lower degrees: any nonzero homogeneous polynomial vanishing on the subspaces could be multiplied by a monomial to get one of degree \(r\). For \(N=D_m(r)\) take trial subspaces spanned by \(e_j+t_{ij}f_j\) in symplectic dual coordinates. For each multidegree \(|\mu|=r\), the coefficient rows of \(\prod_j(e_j+t_{ij}f_j)^{\mu_j}\) are, up to nonzero column factors, evaluations of the distinct monomials \(t^\beta\), \(0\le\beta\le\mu\). They have full column rank for a generic choice of at least \(\prod_j(1+\mu_j)\) points: otherwise all the evaluation vectors would lie in a proper linear subspace. These finitely many simultaneous rank conditions and adjacent transversality hold on a nonempty Zariski open set. Balancing the \(\mu_j\)'s maximizes the product. Move the first space to the required \(W_1\) by a symplectic linear map. Thus at least one minor for (3), written in \(T_1,\dots,T_{N-1}\), is a nonzero polynomial and cannot vanish identically on the open set in (2). Choose these factors there, fill any extra unused positions, and reserve the final 17 for the linear correction.
 
Change the homogeneous degree \(j\) wall term by \(p_i(t)\), \(3\le j\le k+1\). The change of contact position begins at order \(j\), and that of the outgoing direction has leading term \(2s_i C_i^{-t}\nabla p_i(C_i^{-1}x_i)\), by the kick calculation. Undoing the old kick leaves this vertical vector unchanged. Pulling it to the starting section gives the Hamilton vector field of \(-2s_i p_i(C_i^{-1}d_i X_i)\), with \(X_H=(H_y,-H_x)\). Contributions add at this order, since all cross terms have larger degree. If current and target jets match through degree \(j-2\), the first discrepancy after composing on the left by the inverse current jet is a homogeneous Hamilton vector field: the symplectic identity implies its contraction with the symplectic form is closed, and contraction with the radial field divided by \(j\) gives a homogeneous primitive. Equation (3) expresses that primitive as the required sum, so prescribing wall terms inductively realizes all orders.
 
For the lower bounds, the space of allowed wall jets is an open subset of \(q\) copies of the polynomial space on \(m\) variables of degrees \(2,\dots,k+1\). The target symplectic jet space has the sum of the corresponding dimensions on \(2m\) variables: quadratic Hamiltonians give the dimension of the linear symplectic group, and higher-order fibers consist of homogeneous Hamiltonians as just shown. Every higher-order direction is attained in the jet group, using a local time-one Hamiltonian flow. The finite-jet wall-to-target map is smooth by transversal reflection. Sard's theorem excludes surjectivity if the source dimension is smaller. Comparing just degree \(k+1\) Hamiltonians gives the second bound.

\section{Planar refinements}
For identity linear return we construct pairwise distinct \(W_i\). Give the wall an oriented arc-length coordinate, tangent obtained by rotating its normal by a positive right angle, and scale its displacement by \(s_i\). In these coordinates the Hessian of the perimeter functional has off-diagonal \(1/l_i\) along the \(i\)th side and diagonal \(1/l_{i-1}+1/l_i-2\kappa_i/s_i\), where curvature \(\kappa_i>0\). This follows by projecting the two endpoint tangent variations onto the side's transverse line, with factors \(-s_i,s_{i+1}\), and adding the normal acceleration contribution \(-2s_i\kappa_i\) in unscaled arc length.
 
Choose vectors \(v_i=r_i(\cos\theta_i,\sin\theta_i)\) with \(r_i>0\), angle increments \(\delta_i>0\) summing to \(2\pi\), \(\delta_{i-1}+\delta_i<\pi\), and \(\det(v_i,v_{i+1})=l_i\). For odd \(q\ge5\) take equal increments and solve the cyclic linear equations for \(\log r_i\), which are nonsingular. For even \(q\ge6\), start with alternating \(a,b>0\), \(a+b=4\pi/q\), and solve \((\sin a/\sin b)^{q/2}=\prod_{i\ {\rm odd}}l_i/\prod_{i\ {\rm even}}l_i\), which has a solution since the ratio runs from zero to infinity. This is the cyclic consistency condition. Perturb the increments keeping their sum and alternating sum of \(\log\sin\delta_i\) fixed. Their differentials are independent since \(\cot a+\cot b>0\). The tangent space imposes zero sum within each parity; every nonempty proper cyclic interval has an indicator not constant on at least one parity. Thus each accidental interval sum of \(\pi\) has nonzero derivative along the constraint surface and can be avoided simultaneously. The directions are now distinct.
 
The determinant conditions give \(v_{i-1}/l_{i-1}+v_{i+1}/l_i=\lambda_i v_i\), with \(\lambda_i>0\) since the neighbors differ in angle by less than \(\pi\). Choose positive curvatures with diagonal \(-\lambda_i\). The two columns of the \(v_i\) then give independent periodic Hessian solutions. Adjacent mixed terms never vanish, so any two adjacent variations determine a solution to the linearized reflection recurrence from perimeter stationarity. The linear return is identity, and the \(W_i\) have exactly the constructed distinct directions, up to scalar at each site. In two variables the degree-\(r\) powers of \(r+1\) distinct lines are independent by the Vandermonde determinant. This proves the identity-linear-part bound; once the return is identity to order \(q-2\), changing a single wall's degree-\(q\) term gives a nonzero order-\((q-1)\) difference if necessary.

For arbitrary planar linear return, alternate signs of \(X_i\) in (2) so the allowed scalars \(a_i=-T_i\) satisfy \(a_i>-c_i\). Endpoint sign changes just modify the target determinant-one matrix. First realize it for \(q\ge7\): leave the final five factors open and choose all but the last two earlier scalars arbitrarily. With their product removed on the right, write the remaining target's bottom row as \((C,D)\). Multiplying it on the right by \(J(u)^{-1}J(v)^{-1}\) changes the bottom right entry to \(-D+v(C+uD)\). Make this negative: use \(v=0\) when \(D>0\), large positive \(u,v\) when \(D<0\), and a sufficiently small \(v\) of opposite sign to \(C\) when \(D=0\). Denote the new target's other entries by \(B',C'\) and bottom right \(S<0\). For the last five, in right-to-left order \(a,b,c,d,e\), the equations are
\[
         S=b+d-bcd,\quad B'=eS+bc-1,\quad C'=-aS+1-cd .
\]
Choose small positive \(b,d\), set \(c=(b+d-S)/(bd)\), and solve for positive \(a,e\) (both \(bc,cd\) tend to infinity). The last entry follows from determinant one. Varying \(c,a,e\) moves \(S,C',B'\) independently, so this is a regular solution in the open inequalities.
 
For clarity, let \(K_j\) be the continuant of \(j\) scalars with unit off-diagonal entries, \(K_0=1,K_{-1}=0\). The recurrence gives \(W_i=W_h\) precisely when \(K_{h-i-1}(a_{i+1},\dots,a_{h-1})=0\). Write \(D_*,B_*\) for the target bottom-right and top-right entries. If \(D_*\ne0\), the only equation on the middle variables is \(K_{q-2}(a_2,\dots,a_{q-1})=-D_*\); the two ends are uniquely restored. If \(D_*=0\), \(W_q=W_1\) is forced; instead \(K_{q-3}(a_2,\dots,a_{q-2})=B_*\ne0\), which allows solving \(K_{q-2}=0\) for \(a_{q-1}\); \(a_1\) is free and \(a_q\) determined. These descriptions follow by multiplying the endpoint factors and solving with the indicated nonzero entries.
 
Each \(K_j-\lambda\), \(j\ge3\), is irreducible: as a linear polynomial in its last variable its two coefficients \(K_{j-1},-K_{j-2}-\lambda\) are coprime, because the latter omits the penultimate variable and the corresponding coefficients of the former are \(K_{j-2},-K_{j-3}\), which are coprime by recurrence. The regular open real family from the factorization is Zariski dense in the indicated hypersurface (one can solve rationally for the last variable where its coefficient does not vanish). No smaller-degree proper-interval continuant vanishes identically there. When \(D_*=0\), the longest interval among \(W_1,\dots,W_{q-1}\) is already nonzero by \(B_*\ne0\). Avoiding all other relevant zero conditions leaves at least \(q-1\) distinct directions, hence enough when \(q-1\ge k+2\).

\section{Real-analytic convex closure}
Take small closed wall patches realizing the prescribed jets by strictly concave polynomial graphs. Their convex hull has smooth support function near each \(n_i\): condition (1) ensures that its support point comes from the interior of just the corresponding patch, and strict concavity makes that point unique. The spherical matrix \(\nabla^2 h+hI\) is positive definite there, as the derivative of the inverse Gauss map \(u\mapsto h(u)u+\nabla h(u)\). Smooth the support function by convolution with a nonnegative approximate identity on the rotation group and add a small positive constant. This gives global positivity. Paste back \(h\) using fixed smaller local cutoffs where the smoothed functions converge in \(C^2\); positivity persists there. The homogeneous extension is convex since its Hessian is nonnegative away from the origin and convexity on lines through the origin follows by a limit of nearby lines. This first constructs a smooth body with the desired local walls.
 
Approximate the smooth support function by spherical polynomials in an arbitrarily high finite \(C^s\) norm (smoothly extend to an annulus, use Gaussian smoothing, and Taylor approximation on a compact neighborhood). Evaluation of the jets of order \(k+2\) at the finitely many \(n_i\) is surjective for smooth functions using disjoint coordinate disks. By density the image of polynomials is the same finite-dimensional space. A fixed linear right inverse corrects the small jet errors without losing strict positivity. The inverse Gauss parametrizations and then the local graphs agree through order \(k+1\). Strict convexity puts each open orbit chord inside, so no earlier wall hit changes the orbit. Its distinct vertices certify minimal period.

\section{Consequences and scope}
Take a target that is the jet of the local time-one Hamiltonian flow for \(H(z)=\sum_{a=1}^{2m}z_a^{k+1}\). On the unit sphere \(|X_H|>0\). The return has an isolated fixed point with first difference of order \(k\); in a sufficiently small fixed neighborhood, the volume of \(\{|F(z)-z|<\varepsilon\}\) is asymptotic to a positive constant times \(\varepsilon^{2m/k}\), for any positive continuous density. Indeed, rescaling \(z=\varepsilon^{1/k}w\) confines the domain uniformly, and the limiting boundary has one point on each ray. Consequently the largest achievable order has a lower bound \(m q^{1/m}-O_m(1)\) as \(q\to\infty\), using \(D_m(r)\le (1+r/m)^m\). We do not assert a matching upper bound for that different question.
 
If \(I_m(r)\) denotes the least number of real Lagrangians satisfying (3), the sufficient worst-case threshold with separately fixed lower-order wall jets is between \(I_m(k+1)\) and \(I_m(k+1)+16\): the upper proof uses any spanning configuration and its open adjacent-transverse perturbations, and the top-order variation formula gives necessity. This does not replace the full-jet dimension lower bound when lower wall terms can vary too.
 
For \(m=2\) this interpolation number is known exactly:
\[
 I_2(r)=\left\lceil (r+3)(r+2)/6\right\rceil+\mathbf{1}_{\{r=4\}}.
\]
Indeed the dual of (3) is restriction of degree-\(r\) polynomials on projective three-space to the involutive lines. The maximal-rank theorem of L{\o}w, Pereira, Peters and Wold, \href{https://arxiv.org/abs/1308.3151}{arXiv:1308.3151}, Theorems 6--7, has the sole exception of seven involutive lines on a quartic (Todd). Dimension forces at least the displayed ceiling; maximal rank gives sufficiency except at seven quartic lines, where eight suffice. The complex maximum rank can be attained over the reals: real symmetric graph matrices are Zariski dense in the complex chart, itself dense in the Lagrangian Grassmannian. Only this refinement uses that theorem.

The finite-order mechanism is related to the highest-order perturbation submersion of Bessa et al., \href{https://arxiv.org/abs/2201.01362}{arXiv:2201.01362}, Definition 4.7 and Theorem 4.8, and to the high-order absolutely periodic orbits studied by Callis, \href{https://arxiv.org/abs/2209.11721}{arXiv:2209.11721}. Here the polygon is fixed, the target is arbitrary, and we give quantitative sufficient and necessary reflection counts. We make no claim of a general solution of the five-period Ivrii problem, or of novelty for the planar existence of order \(q-1\), also discussed by Peng and Wu, \href{https://hexagonmath.org/pdf/2612.04269v1}{Hexagon 2612.04269v1}, Theorem 14.2 (regular polygon, order at least \(\lfloor q^{1/m}\rfloor-1\)).
 
\noindent AI assistance was used.
\end{document}